\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.2cm,vmargin=2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage{pgfplots}
\usepgfplotslibrary{groupplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cC}{\mathcal I}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\up}{^{\uparrow}}
\newcommand{\down}{^{\downarrow}}
\newcommand{\Ys}{Y^{*}}
\newcommand{\xo}{x^{\circ}}
\definecolor{cbblue}{RGB}{0,114,178}
\definecolor{cborange}{RGB}{213,94,0}
\definecolor{cbgreen}{RGB}{0,158,115}
\allowdisplaybreaks
\title{Two-year pulses and constant culls\\ in communities with year classes}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A community of species with year classes is culled for yield. Each species breeds at one age and is culled just before breeding. Recruits of the same year limit each other, and earlier year classes help (gains) or harm (burdens) later ones after lags that may be spread over several years. We ask whether a cull that varies in time can have a larger long-run average yield than the best constant cull, for some timing of the interactions, and what the community does if the best cull is simply repeated. Prices are fixed, there are no costs, and the gains are not too strong compared with the limitation within year classes. We prove the following.

Two years suffice: for every timing, no cull yields more on average than the largest value $V$ of an explicit function of the births in two alternating years. The bound is attained for some timing if a best two-year pulse needs no more parents than were born, and always if there are only burdens.

For one species with a positive growth rate, in which the limitation within year classes exceeds the gains minus the burdens between them, constant culling is best for every timing if and only if this limitation is at least as strong as the sum of all gains and burdens. Two species that only burden each other are always best culled at a constant rate. For a predator and its prey the test is an inequality in two real variables.

A best pulse attracts: if breeding ages and the lags of gains are even and the lags of burdens are odd, and if the shares of a best pulse, none of them above 1, are repeated without any reaction to the state, then the births converge to this pulse from every start in which the year classes it uses are present, with an explicit bound on the sum of all distances. In a degenerate case the limit is composed of equally good pulses.

A constant cull that is best for every timing and takes some animals of every species present is not unstable for any timing. The converse fails: in an example the best constant cull attracts every positive start for every timing, and a pulse yields 13\,\% more.
\end{abstract}

\section{Introduction}

A forest feeds deer, and deer are eaten by a predator. All three have year classes. Seedlings of one spring compete with each other for light, browsing by the deer born two years ago lowers the number of seedlings that establish this year, and a good year for the prey is felt by the predator some years later. Suppose that such a community is culled for yield. The simplest plan is constant: every year the same share of each species is taken. An alternative is a pulse, for example a hard cull of one species in every second year. We ask two questions.
\begin{enumerate}
\item Can a cull that varies in time yield more on average than the best constant cull? The lags with which year classes act on each other are often poorly known. So we ask for conditions under which constant culling is best \emph{for every timing}, that is, for all breeding ages and all distributions of the lags, with the lifetime totals of the effects held fixed.
\item What does the community do if the shares of the best cull are repeated year after year, with no reaction to the state? Does it approach the planned births or does it drift away from them?
\end{enumerate}

\paragraph{What is known.}
For one species with a concave stock-recruitment curve, policies with a constant escapement, which harvest whatever exceeds a fixed level, are optimal in classical models, also in random environments \cite{reed}. In age-structured fisheries with gear that cannot select ages, pulse fishing can be optimal \cite{tahvonen}. For one age-structured stock with selective gear, periodic fishing effort can be better than constant effort, by a numerical verification of second-order conditions \cite{belyakov}. Constant and periodic harvesting of a single population with discrete reproduction are compared in \cite{yakubu}. For logistic and Gompertz models impulsive harvesting can be as good as continuous harvesting but not better \cite{bravermanmamdani}. For general scalar dynamics, conditions are known under which a periodic control does better than the constant control with the same mean \cite{bayen}. Cycles of period two are optimal in some two-sector models of economic growth \cite{benhabib}. For several species, optimal harvesting of a predator-prey metapopulation was studied in \cite{supriatna}, and communities of competing or cooperating logistic species under proportional harvesting in continuous time were studied in \cite{gecek,legovic}.

On the second question, the stability of a harvested stock with a stock-recruitment curve was studied in \cite{goh}. For cooperating logistic species, selective harvesting at maximum sustainable yield does not affect the persistence of the community \cite{legovic}. Stability for all delays is characterized by weak diagonal dominance for Lotka-Volterra equations \cite{hofbauerso}, and delay independent stability of linear difference equations was studied in \cite{henrion,do}. Coexistence and exclusion of year classes in models of biennials and other species that breed once were studied in \cite{davydova,diekmann}.

\paragraph{Results.}
The model is stated in Section \ref{sec:model}. Species $i$ has a coefficient $q_i>0$ of limitation within its year classes, and $P_{ij}$ and $M_{ij}$ are the total gain and the total burden of species $i$ from species $j$, where $j=i$ is allowed. We assume that the gains are not too strong; the precise condition (B) holds whenever no species can be reached from itself along a path of gains. To our knowledge the following results are new.
\begin{itemize}
\item \emph{Two years suffice} (Theorem \ref{thm:two}). For every timing no cull, whatever its period or feedback, yields more on average than the maximum $V$ of an explicit function $\Phi$ of the births in two alternating years. The bound is exact if some best pulse needs no more parents than were born. For webs of burdens only it is always exact (Corollary \ref{cor:burdens}). If the species split into two camps, with gains inside the camps and burdens between them, a constant is best among all pulses (Corollary \ref{cor:camps}).
\item \emph{Tests for constant culling.} For one species with $r>0$ and $q>P-M$ constant culling is best for every timing if and only if $q\ge P+M$ (Corollary \ref{cor:one}). For a predator and its prey the test has two real variables (Corollary \ref{cor:pred}).
\item \emph{A best pulse attracts} (Theorems \ref{thm:max} to \ref{thm:deg}, Corollary \ref{cor:attract}). Global maximality of a pulse implies that a certain matrix $H_U$, which does not depend on the timing, is an M-matrix. If the pulse is admissible, the breeding ages are even, the lags have the right parity and $H_U$ is nonsingular, the births converge to the pulse from every start in which the year classes in use are present. If $H_U$ is singular, the limit is composed of equally good pulses. If $H_U$ is nonsingular, the average distance to the pulse is at most a constant times the average size of errors in the shares and in the births (Corollary \ref{cor:errors}).
\item \emph{Constant culls} (Theorem \ref{thm:const}). A constant cull that is best for every timing and takes some animals of every species present is not unstable for any timing. The converse fails, but at the level of webs, apart from a degenerate case, stability for every timing is equivalent to optimality for suitable prices and growth rates.
\item \emph{If the best constant cull is unstable} (Theorem \ref{thm:average}), and if it takes some animals of every species present, repeating its shares still yields at least as much on average as its equilibrium. A simple feedback rule holds any admissible periodic target (Theorem \ref{thm:rule}).
\end{itemize}
Table \ref{tab:prev} compares two of the results with the closest earlier ones for a single species.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{2.6cm}>{\raggedright}p{5.6cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
Question & Previous best result & Here\\
\midrule
When is a constant policy best? & One species, concave stock-recruitment curve, no effects between year classes: constant escapement is optimal, also in random environments \cite{reed} & One species with $r>0$ and $q>P-M$, effects linear in the exponent, effects between year classes with any lags, constant environment: constant culling is best for every timing iff $q\ge P+M$ (Corollary \ref{cor:one})\\
\addlinespace
Is the best cull stable if it is repeated? & One species, no effects between year classes: local stability is elementary, since the recruitment curve has slope $1$ at the best number of parents; stability of a harvested stock is studied in \cite{goh} & Any number of species with (B), effects linear in the exponent, even breeding ages, lags of the right parity: an admissible best pulse attracts every start in which its year classes are present, up to a degenerate case (Corollary \ref{cor:attract})\\
\bottomrule
\end{tabular}
\caption{Comparison with the closest earlier results. The recruitment curves and the environments differ, so neither column contains the other.}
\label{tab:prev}
\end{table}

\paragraph{Limits.} The gains must satisfy (B). The contest within a year class is linear in the exponent, prices are fixed, there are no costs, the environment is constant, each species breeds at one age, and a cull hits no animal that would still have acted on others. Convergence can be slow, and births can become very small on the way. The loss of a population at small numbers is not part of the model. Section \ref{sec:scope} gives the details.

\paragraph{Idea of the proofs.} For fixed births the lags matter only through the weighted averages of births that each year feels. In the theorem on two years we forget everything about these averages except majorization, which leaves one constraint per species, however many species act on it. In an optimum of the relaxed problem the constraint is either active in a year, or the species has no births in that year. Then the years decouple into pairs. For the second theorem we test the optimality of a pulse against births of period six. This gives an inequality that is stronger than the second-order condition of $\Phi$. It implies that $H_U$ is an M-matrix. With births counted positively in even years and negatively in odd years the dynamics is then a cooperative system with a linear bound on the sum of all deviations.

\section{Model and admissible culls}\label{sec:model}

\paragraph{Births.} There are $n$ species. Time is measured in years $t\in\Z$, and $b_i(t)\ge0$ is the number of recruits of species $i$ in year $t$, called \emph{births}. Species $i$ breeds at one age $T_i\ge1$. In year $t$ the $b_i(t-T_i)$ animals of age $T_i$ are culled down to $s_i(t)$ animals, the \emph{parents}. These breed once and then play no further role:
\begin{equation}\label{eq:model}
\begin{gathered}
 b_i(t)\,e^{q_ib_i(t)}=s_i(t)\,e^{r_i-L_i(t)},\qquad 0\le s_i(t)\le b_i(t-T_i),\\
 L_i(t)=\sum_j\bigl[M_{ij}\,(k^-_{ij}*b_j)(t)-P_{ij}\,(k^+_{ij}*b_j)(t)\bigr].
\end{gathered}
\end{equation}
Here $r_i\in\R$ is a growth rate and $q_i>0$ measures the limitation within a year class. The numbers $P_{ij}\ge0$ (\emph{gains}) and $M_{ij}\ge0$ (\emph{burdens}) are the lifetime totals of the effects of species $j$ on species $i$. The case $i=j$ describes effects between year classes of the same species, and both numbers may be positive. The $k^\pm_{ij}$ are probability measures on lags, and $(k*b)(t)=\sum_{a\ge1}k(a)b(t-a)$. We call $L_i$ the \emph{load} of species $i$. Since $y\mapsto ye^{q_iy}$ is increasing, $b_i(t)$ is determined by the past and by $s_i(t)$. Conversely, given the births, the parents needed are
\begin{equation}\label{eq:parents}
 s_i(t)=b_i(t)\,e^{q_ib_i(t)-r_i+L_i(t)} .
\end{equation}

\paragraph{Timing.} A \emph{timing} consists of the breeding ages $T_i$ and of the measures $k^\pm_{ij}$, where $k^\pm_{ij}$ lives on the lags $1,\dots,T_j$. So an animal has done all its acting when it is culled at the age $T_j$. This is what makes the cull selective: it removes no animal that would still have acted. The proofs do not use the restriction to lags of at most $T_j$, only that all lags are bounded. We write $m$ for a bound on all lags and breeding ages. The history consists of the births in the years $-m\le t<0$. The totals $P,M$ and $q,r$ are fixed throughout, and \emph{for every timing} means for all breeding ages and all these measures.

\paragraph{Culls and yield.} An \emph{admissible cull} is any choice of $s_i(t)$ with $0\le s_i(t)\le b_i(t-T_i)$. It may depend on time and on the state in any way. An animal of species $i$ that is culled brings the price $p_i>0$. The long-run average yield is
\[J=\limsup_{N\to\infty}\frac1N\sum_{t=0}^{N-1}\sum_ip_i\bigl(b_i(t-T_i)-s_i(t)\bigr).\]

\paragraph{The assumption on the gains.} A \emph{Z-matrix} is a real square matrix whose off-diagonal entries are at most 0. It is an \emph{M-matrix} if all its real eigenvalues are at least 0. We use the following classical facts. A Z-matrix $\diag(d)-G$ with $d_i>0$ and $G\ge0$ entrywise is an M-matrix iff the spectral radius of $\diag(d)^{-1}G$ is at most 1, and a nonsingular one iff it is below 1. The inverse of a nonsingular M-matrix is nonnegative. Principal submatrices of (nonsingular) M-matrices are (nonsingular) M-matrices, and the same holds for products with positive diagonal matrices. The sum of an M-matrix and a positive diagonal matrix is a nonsingular M-matrix. A Z-matrix that is entrywise at least as large as a nonsingular M-matrix is a nonsingular M-matrix. Let $Q=\diag(q)$. Except where stated otherwise we assume
\begin{equation*}\tag{B}
 Q-P\ \text{is a nonsingular M-matrix.}
\end{equation*}
Without gains nothing is assumed. If gains go only up a food web and no species gains from its own year classes, (B) holds as well, because $P$ is nilpotent.

\begin{lemma}\label{lem:bounded}
Under {\upshape(B)} all solutions of \eqref{eq:model} are bounded, for every timing and every admissible cull.
\end{lemma}
\begin{proof}
Let $\beta_i$ be the maximum of $b_i$ on $[-m,N]$. If it is not attained in the history, let $t\ge0$ be the first year in which it is attained. Then $s_i(t)\le b_i(t-T_i)\le b_i(t)$, and \eqref{eq:model} gives $q_i\beta_i\le r_i+\sum_jP_{ij}\beta_j$. So in all cases $Q\beta\le h+P\beta$ with a vector $h\ge0$ that does not depend on $N$, and $\beta\le(Q-P)^{-1}h$.
\end{proof}

\paragraph{Why (B) is needed.} Suppose that the spectral radius $\rho$ of $Q^{-1}P$ is above 1. Let $v\ge0$, $v\ne0$, $Pv=\rho Qv$. Take $T_i=2$ and all gains at lag 2 and all burdens at lag 1, and births $\lambda v$ in even years and 0 in odd years. No burden is felt in even years, and the parents needed in even years are the share $\exp(-r_i-\lambda(\rho-1)q_iv_i)$ of the animals present. On the support of $v$ this share tends to 0 as $\lambda\to\infty$. So the births are admissible for large $\lambda$, and the average yield grows linearly in $\lambda$ without bound.

\paragraph{Two-year pulses.} A \emph{pulse} is a vector $x=(x_i(0),x_i(1))_{i}\ge0$. It stands for births of period two, and the argument $t$ of $x_i(t)$ is read modulo 2. Put
\begin{equation}\label{eq:Phi}
\begin{aligned}
 E_i(t)&=\exp\Bigl(q_ix_i(t)-r_i-\sum_jP_{ij}x_j(t)+\sum_jM_{ij}x_j(t+1)\Bigr),\\
 \Phi(x)&=\frac12\sum_{t=0,1}\sum_ip_i\,x_i(t)\bigl(1-E_i(t)\bigr).
\end{aligned}
\end{equation}
A \emph{parity timing} is one in which all $T_i$ and all lags of gains are even and all lags of burdens are odd. For such a timing the births $x$ need $s_i(t)=x_i(t)E_i(t)$ parents, by \eqref{eq:parents}, and $x_i(t-T_i)=x_i(t)$. So $E_i(t)$ is the \emph{share} of the year class that is left to breed, and $\Phi(x)$ is the average yield. The pulse is \emph{admissible} if $E_i(t)\le1$ wherever $x_i(t)>0$. The simplest parity timing is $T_i=2$ for all $i$, gains at lag 2, burdens at lag 1. We call it the \emph{basic timing} (Figure \ref{fig:timing}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,x=1.7cm,y=0.95cm,>={Stealth[length=5pt]}]
\foreach \t in {0,...,6}{\draw[gray!60,very thin] (\t,-0.15)--(\t,3.25); \node[below] at (\t,-0.62) {\t};}
\node[left] at (-0.25,-0.85) {year $t$};
\draw[->] (-0.2,-0.15)--(6.75,-0.15);
\foreach \t/\y in {0/2.7,2/1.75,4/0.8}{
 \draw[line width=5pt,cbblue!45] (\t,\y)--(\t+1.97,\y);
 \fill[cbblue] (\t,\y) circle (2.6pt);
 \draw[very thick] (\t+1.93,\y-0.17)--(\t+1.93,\y+0.17);
}
\node[above,fill=white,inner sep=1pt,align=center] at (1.0,2.83) {born in year 0};
\node[above,fill=white,inner sep=1pt,align=center] at (3.0,1.88) {born in year 2};
\node[above,fill=white,inner sep=1pt,align=center] at (5.0,0.93) {born in year 4};
\fill[cbblue] (6,-0.15) circle (2.6pt);
\foreach \t/\ya/\yb in {2/2.7/1.75,4/1.75/0.8,6/0.8/-0.15}{\draw[->,thick,cbblue] (\t,\ya-0.2)--(\t,\yb+0.14);}
\foreach \t/\y in {1/2.7,3/1.75,5/0.8}{
 \draw[->,thick,dashed,cborange] (\t,\y-0.12)--(\t,0.0);
 \draw[draw=cborange,fill=white,thick] (\t,-0.15) circle (2.6pt);}
\draw[line width=5pt,cbblue!45] (6.75,2.95)--(7.0,2.95); \node[right] at (7.05,2.95) {year class};
\draw[very thick] (6.88,2.28)--(6.88,2.62); \node[right] at (7.05,2.45) {cull, then breeding};
\draw[->,thick,cbblue] (6.88,2.15)--(6.88,1.75); \node[right] at (7.05,1.95) {gain, lag 2};
\draw[->,thick,dashed,cborange] (6.88,1.65)--(6.88,1.25); \node[right] at (7.05,1.45) {burden, lag 1};
\fill[cbblue] (6.88,0.95) circle (2.6pt); \node[right] at (7.05,0.95) {births};
\draw[draw=cborange,fill=white,thick] (6.88,0.45) circle (2.6pt); \node[right] at (7.05,0.45) {no births};
\end{tikzpicture}
\caption{The basic timing with a pulse that uses every second year class. Gains reach the births two years later, in a year with births. Burdens reach the following year, in which nothing is born, so that no burden is felt. The other extreme are constant births, for which every year feels all gains and all burdens.}
\label{fig:timing}
\end{figure}

For constant births $x_i(0)=x_i(1)=x_i$ we write $Y(x)$ in place of $\Phi(x)$, so
\[Y(x)=\sum_ip_ix_i(1-E_i),\qquad E_i=\exp\bigl(((Q-P+M)x)_i-r_i\bigr).\]
These births are an equilibrium of \eqref{eq:model} under constant shares $E_i$ for \emph{every} timing. The \emph{best constant yield} $\Ys$ is the maximum of $Y$ over all admissible constants, that is, those with $E_i\le1$ wherever $x_i>0$. It exists, since the set of these constants is closed and, by (B), bounded. We say that \emph{constant culling is best for a timing} if $J\le\Ys$ for all admissible culls and all histories. Put
\[V=\sup_{x\ge0}\Phi(x).\]
No condition on the shares is imposed in the definition of $V$.

\section{Two years suffice}\label{sec:two}

\begin{theorem}\label{thm:two}
Assume {\upshape(B)}.
\begin{enumerate}
\item[(a)] The value $V$ is finite and attained, and $J\le V$ for every timing, every admissible cull and every history.
\item[(b)] At a maximizer $x$ of $\Phi$, for all $i,t$ with $x_i(t)>0$ and with $S_k(t)=p_kx_k(t)E_k(t)$,
\begin{equation}\label{eq:stat}
 p_i-S_i(t)\Bigl(\frac1{x_i(t)}+q_i\Bigr)+\sum_kP_{ki}S_k(t)-\sum_kM_{ki}S_k(t+1)=0 .
\end{equation}
In particular $E_i(t)\le1/(1+q_ix_i(t))<1$ if no species, $i$ included, gains from $i$.
\item[(c)] If some maximizer of $\Phi$ is admissible, then $V$ is the largest value of $J$ over all timings, admissible culls and histories. It is attained with the basic timing. In this case constant culling is best for every timing if and only if $\Phi(x)\le\Ys$ for all pulses $x$. The direction ``if'' holds without the condition on the maximizer.
\end{enumerate}
\end{theorem}

For births that are $N$-periodic, $N\ge1$, and for any measures $k^\pm_{ij}$ on finitely many lags, let
\[\cY(b)=\frac1N\sum_{t=1}^N\sum_ip_i\bigl(b_i(t)-s_i(t)\bigr),\qquad s_i(t)\text{ from \eqref{eq:parents}} .\]
The main step is the following bound. It does not contain the condition $s_i(t)\le b_i(t-T_i)$, and we use this in Section \ref{sec:attract}.

\begin{proposition}\label{prop:core}
Assume {\upshape(B)}. Then $V$ is finite and attained, and $\cY(b)\le V$ for all periodic $b\ge0$ and all probability measures $k^\pm_{ij}$ on finitely many lags.
\end{proposition}

\begin{proof}[Proof of Theorem \ref{thm:two} from Proposition \ref{prop:core}]
(a) Let $b$ be a solution. It is bounded by Lemma \ref{lem:bounded}. Let $N>m$, and let $\tilde b$ be the $N$-periodic sequence with $\tilde b=b$ on $\{0,\dots,N-1\}$. The loads of $\tilde b$ and $b$ agree for $m\le t<N$. The remaining years and the shifts by $T_i$ change sums by $O(1)$ as $N\to\infty$, so
\[\sum_{t=0}^{N-1}\sum_ip_i\bigl(b_i(t-T_i)-s_i(t)\bigr)\le N\,\cY(\tilde b)+O(1)\le NV+O(1).\]

(b) The left side of \eqref{eq:stat} is $2\,\partial\Phi/\partial x_i(t)$. If $P_{ki}=0$ for all $k$, then \eqref{eq:stat} gives $S_i(t)(1/x_i(t)+q_i)\le p_i$.

(c) Let $x$ be an admissible maximizer. Take the basic timing, the history $x$ and the parents $s_i(t)=E_i(t)x_i(t)$. The solution is $x$, and it yields $\Phi(x)=V$ on average. So $V$ is the largest value of $J$. If $\Phi\le\Ys$, then $J\le V\le\Ys$ for every timing. If $\Phi$ exceeds $\Ys$ somewhere, then $V>\Ys$ and the maximizer is a cull that beats the best constant one.
\end{proof}

\subsection{Majorization}

For $f\in\R^N$ let $f\down$ and $f\up$ be the vectors with the same entries in nonincreasing and nondecreasing order. We write $f\prec g$ if $\sum_{l\le a}f\down(l)\le\sum_{l\le a}g\down(l)$ for $a=1,\dots,N$, with equality for $a=N$. The following facts are classical.
\begin{enumerate}
\item[(S1)] We have $f\prec g$ iff $f=Ag$ for a doubly stochastic matrix $A$. In particular, an average of permuted copies of $g$ is majorized by $g$, and $f\prec g$ implies $-f\prec-g$.
\item[(S2)] If $f_j\prec g_j$ for all $j$, then $\sum_jf_j\prec\sum_jg_j\down$. Indeed, the sum of the $a$ largest entries of a sum of vectors is at most the sum of the corresponding quantities.
\item[(S3)] If $f,g\in\R^N$ have nonnegative entries, then $\sum_lf\up(l)g\down(l)\le\sum_lf(l)g(l)$.
\item[(S4)] If two entries $f(l)\le f(l')$ of $f$ are replaced by $f(l)-\varepsilon$ and $f(l')+\varepsilon$ with $\varepsilon\ge0$, the new vector majorizes $f$.
\end{enumerate}

\subsection{The relaxed problem}

Fix $N\ge1$ and a cap $K>0$. For $x_i\in[0,K]^N$, $i=1,\dots,n$, put
\begin{equation}\label{eq:w}
 w_i(l)=\sum_jM_{ij}\,x_j\up(N+1-l)-\sum_jP_{ij}\,x_j\up(l),\qquad l=1,\dots,N .
\end{equation}
This is nonincreasing in $l$. In words: sort the births of every species, so that the index $l$ runs from the poorest to the richest year. Then $w_i$ is the most uneven load that the given births can produce. The year $l$ gets all its gains from births of its own rank $l$ and all its burdens from births of the opposite rank $N+1-l$, so rich years feel large gains and small burdens. Every real timing spreads the effects more evenly. This is the meaning of the constraint $L_i\prec w_i$. For loads $L_i\in\R^N$ with $L_i\prec w_i$ let
\begin{equation}\label{eq:F}
 F(x,L)=\sum_{l=1}^N\sum_i\bigl[p_ix_i(l)-S_i(l)\bigr],\qquad S_i(l)=p_ie^{-r_i}\,x_i(l)\,e^{q_ix_i(l)+L_i(l)} .
\end{equation}

If $b$ is $N$-periodic with entries at most $K$, then $k*b_j$, as a vector in $\R^N$, is an average of cyclic shifts of $b_j$. By (S1) and (S2) the loads of $b$ satisfy $L_i\prec w_i(b)$. So $N\cY(b)=F(b,L)$ is a value of the relaxed problem
\begin{equation}\label{eq:relaxed}
 \text{maximize }F(x,L)\text{ over }x\in[0,K]^{nN},\ L_i\prec w_i\ (i=1,\dots,n).
\end{equation}
All influences on species $i$ have been collected in one constraint. For $N=2$ every pulse $x\in[0,K]^{2n}$, with the two sums over $j$ in the exponents of \eqref{eq:Phi} as loads, is feasible as well, by (S2), and there $F=2\Phi(x)$.

The feasible set of \eqref{eq:relaxed} is compact and $F$ is continuous, so a maximizer $(x,L)$ exists. We may assume that every $x_i$ is nondecreasing and every $L_i$ is nonincreasing. Indeed, permuting the entries of $x_i$ and $L_i$ by the same permutation changes neither $F$ nor the constraints, since $w$ depends only on the sorted births. So $x_i=x_i\up$ can be achieved. After that, replacing $L_i$ by $L_i\down$ does not increase $\sum_lS_i(l)$, by (S3). We fix a maximizer of this kind.

\subsection{A bound that does not depend on the cap}

\begin{lemma}\label{lem:cap}
There is $K_0$, independent of $N$ and $K$, such that $x_i(l)<K_0$ for all $i$ and $l$.
\end{lemma}
\begin{proof}
Let $\bar S_i=\max_lS_i(l)$. We claim that
\begin{equation}\label{eq:Sbar}
 q_i\bar S_i\le p_i+\sum_kP_{ki}\bar S_k .
\end{equation}
Let $\bar S_i>0$ be attained at $l_0$, so $x_i(l_0)>0$. Lower $x_i(l_0)$ by a small $\varepsilon>0$ and call the new births $\tilde x$. Write $L_k=A_kw_k$ with $A_k$ doubly stochastic, and let $w'_k$ be the vector that arises from \eqref{eq:w} if the sorted births $x_j\up=x_j$ are replaced by the vectors $\tilde x_j$, which need not be sorted. By (S2) $w'_k\prec w_k(\tilde x)$. So $\tilde L_k=A_kw'_k$ is feasible for $\tilde x$. Moreover $w'_k\le w_k+\varepsilon P_{ki}e_{l_0}$ with the unit vector $e_{l_0}$, so $\tilde L_k\le L_k+\varepsilon P_{ki}A_ke_{l_0}$, and the entries of $A_ke_{l_0}$ are nonnegative and have the sum 1. As $(x,L)$ is a maximizer,
\[0\ge F(\tilde x,\tilde L)-F(x,L)\ge\varepsilon\Bigl[-p_i+\bar S_i\Bigl(\frac1{x_i(l_0)}+q_i\Bigr)-\sum_kP_{ki}\bar S_k\Bigr]-O(\varepsilon^2),\]
which proves \eqref{eq:Sbar}. The matrix $Q-P\T$ is a nonsingular M-matrix, so $\bar S\le(Q-P\T)^{-1}p$, a bound that does not depend on $N$ and $K$.

Let $\bar x_i=\max_lx_i(l)$. If $\bar x_i\ge1$, we use $L_i\ge\min_lw_i(l)\ge-\sum_jP_{ij}\bar x_j$ and $p_ie^{-r_i}\bar x_ie^{q_i\bar x_i+L_i}\le\bar S_i$ at an entry with $x_i=\bar x_i$. This gives $q_i\bar x_i\le\log(\bar S_i/p_i)+r_i+\sum_jP_{ij}\bar x_j$. If $\bar x_i<1$, then $q_i\bar x_i\le q_i$. So $Q\bar x\le h+P\bar x$ with $h\ge0$ independent of $N$ and $K$, and $\bar x\le(Q-P)^{-1}h$.
\end{proof}

From now on $K\ge K_0$. Then the births of the maximizer can be raised a little without reaching the cap.

\subsection{Years with slack have no births}

Fix $i$. Let $\mathcal L(a)=\sum_{l\le a}L_i(l)$ and $\mathcal W(a)=\sum_{l\le a}w_i(l)$ for $0\le a\le N$. Then $\mathcal L\le\mathcal W$, with equality at $0$ and $N$. The indices $a$ with equality cut $\{1,\dots,N\}$ into \emph{blocks} $\{\alpha+1,\dots,\beta\}$, where $\alpha<\beta$ are consecutive indices with equality. If a block has one element $l$, then $L_i(l)=w_i(l)$.

\begin{lemma}\label{lem:slack}
Let $\{\alpha+1,\dots,\beta\}$ be a block with at least two elements. If $\mathbf e\in\R^N$ is small enough, vanishes outside the block and has the sum $0$, then $L_i+\mathbf e\prec w_i$.
\end{lemma}
\begin{proof}
If $\alpha\ge1$, then $L_i(\alpha)=\mathcal L(\alpha)-\mathcal L(\alpha-1)\ge w_i(\alpha)\ge w_i(\alpha+1)>\mathcal L(\alpha+1)-\mathcal L(\alpha)=L_i(\alpha+1)$, since there is equality at $\alpha$ and strict inequality at $\alpha+1$. In the same way $L_i(\beta)>L_i(\beta+1)$ if $\beta<N$. So for small $\mathbf e$ the entries of $L_i+\mathbf e$ in the block stay strictly between those before and those after the block. For $a\le\alpha$ and for $a\ge\beta$ the sum of the $a$ largest entries does not change. For $\alpha<a<\beta$ it changes by at most $\sum_l|\mathbf e(l)|$, which is smaller than $\mathcal W(a)-\mathcal L(a)$ if $\mathbf e$ is small.
\end{proof}

\begin{lemma}\label{lem:zero}
If a block of species $i$ has at least two elements, then $x_i=0$ on it.
\end{lemma}
\begin{proof}
\emph{The function $S_i$ is constant on the block.} Suppose $S_i(l)>S_i(l')$ for two of its elements. Lower $L_i(l)$ by $\varepsilon$ and raise $L_i(l')$ by $\varepsilon$. This is feasible by Lemma \ref{lem:slack}, and $\sum S_i$ changes by $-\varepsilon(S_i(l)-S_i(l'))+O(\varepsilon^2)<0$, a contradiction.

\emph{The constant is $0$.} Suppose $S_i=S>0$ on the block. Then $x_i>0$ there. Let $l=\alpha+1$ and $l'=\beta$ be its first and last element, so $0<x_i(l)\le x_i(l')$. Replace $x_i(l)$ by $x_i(l)-\varepsilon$ and $x_i(l')$ by $x_i(l')+\varepsilon$, and call the new births $\tilde x$. With $\chi(y)=\log y+q_iy$ let
\[\Delta=\chi(x_i(l)-\varepsilon)-\chi(x_i(l)),\qquad\Delta'=\chi(x_i(l')+\varepsilon)-\chi(x_i(l')),\qquad\bar\Delta=\tfrac12(\Delta+\Delta').\]
Replace $L_i(l)$ by $L_i(l)-\Delta+\bar\Delta$ and $L_i(l')$ by $L_i(l')-\Delta'+\bar\Delta$, and leave all other loads unchanged. Call the result $\tilde L$. The change of $L_i$ is of order $\varepsilon$ and has the sum 0, so $\tilde L_i\prec w_i$ by Lemma \ref{lem:slack}. By (S4) $x_i\prec\tilde x_i$. By (S1) and (S2) this gives $w_k\prec w_k(\tilde x)$ for every $k$, for gains and for burdens. Hence $\tilde L_k\prec w_k\prec w_k(\tilde x)$ for all $k$, including $k=i$, and $(\tilde x,\tilde L)$ is feasible. The sum of the births has not changed, and both $S_i(l)$ and $S_i(l')$ have become $Se^{\bar\Delta}$. Since $\chi$ is strictly concave and $x_i(l)\le x_i(l')$,
\[2\bar\Delta=[\chi(x_i(l')+\varepsilon)-\chi(x_i(l'))]-[\chi(x_i(l))-\chi(x_i(l)-\varepsilon)]<0 .\]
So $F$ has increased, a contradiction. Hence $S_i=0$ and $x_i=0$ on the block.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of Proposition \ref{prop:core}]
For each $i$ and $l$ either $x_i(l)=0$ or $L_i(l)=w_i(l)$, by Lemma \ref{lem:zero}. Since $x_j\up=x_j$, the maximum of \eqref{eq:relaxed} is
\begin{align*}
 F(x,L)&=\sum_{l=1}^N\sum_ip_ix_i(l)\Bigl[1-\exp\Bigl(q_ix_i(l)-r_i-\sum_jP_{ij}x_j(l)+\sum_jM_{ij}x_j(N+1-l)\Bigr)\Bigr]\\
 &=\sum_{l=1}^N\Phi\bigl(x(l),x(N+1-l)\bigr)\le N\max_{[0,K_0]^{2n}}\Phi .
\end{align*}
The second equality holds because each year $l$ appears in the two terms for $l$ and $N+1-l$ of the last sum, each time with the factor $\frac12$. For $N=2$ this shows $2\Phi\le2\max_{[0,K_0]^{2n}}\Phi$ on $[0,K]^{2n}$ for every $K\ge K_0$. So $V=\max_{[0,K_0]^{2n}}\Phi$ is finite and attained. For general $N$ and $b$ take $K\ge K_0$ larger than all entries of $b$. Then $N\cY(b)\le NV$.
\end{proof}

\section{When is constant culling best?}\label{sec:when}

\subsection{Burdens only, and two camps}

\begin{corollary}[burdens only]\label{cor:burdens}
If $P=0$, then $V$ is the largest value of $J$ over all timings, admissible culls and histories, for all $q,r,p,M$. Constant culling is best for every timing if and only if $\Phi(x)\le\Ys$ for all pulses $x$.
\end{corollary}
\begin{proof}
By Theorem \ref{thm:two}(b) every maximizer of $\Phi$ is admissible. Apply Theorem \ref{thm:two}(c).
\end{proof}

\begin{corollary}[two camps]\label{cor:camps}
Assume {\upshape(B)}, and suppose that the species split into two groups, one of which may be empty, with gains only within the groups and burdens only between them. Then $V$ is the maximum of $Y$ over all constants $x\ge0$. If this maximum is attained at an admissible constant, constant culling is best for every timing. In particular this holds for two species that burden each other and have no other effects.
\end{corollary}
\begin{proof}
Put $z_i(t)=x_i(t)$ for the first group and $z_i(t)=x_i(t+1)$ for the second. Gains stay within a year and a group, and burdens change both the year and the group. So for $i$ in the first group $E_i(t)$ depends on $z(t)$ only, for $i$ in the second group $E_i(t+1)$ depends on $z(t)$ only, and $\Phi(x)=\frac12[Y(z(0))+Y(z(1))]\le\max Y$. For burdens only, a constant that maximizes $\Phi$ is admissible by Theorem \ref{thm:two}(b).
\end{proof}

\subsection{A sufficient condition and the case of one species}

Let $H=Q-P-M$, the limitation within year classes minus all gross effects between them.

\begin{proposition}\label{prop:suff}
Assume {\upshape(B)}. Let $\xo>0$ be a constant with shares $E_i\le1$, and put $\omega_i=p_iE_i$. Suppose
\begin{equation}\label{eq:foc}
 p_k-\omega_k=\sum_i\omega_i\xo_i(Q-P+M)_{ik}\quad\text{for all }k
\end{equation}
and that $\diag(\omega)H+H\T\diag(\omega)$ is positive semidefinite. Then $V=Y(\xo)=\Ys$, and constant culling is best for every timing.
\end{proposition}
\begin{proof}
Let $x=\xo+u$ be a pulse and $\lambda_i(t)=q_iu_i(t)-\sum_jP_{ij}u_j(t)+\sum_jM_{ij}u_j(t+1)$. The shares of $x$ are $E_ie^{\lambda_i(t)}\ge E_i(1+\lambda_i(t))$. Since $x\ge0$,
\[2\Phi(x)\le2Y(\xo)+\sum_{t,i}\bigl[(p_i-\omega_i)u_i(t)-\omega_i\xo_i\lambda_i(t)\bigr]-\sum_{t,i}\omega_iu_i(t)\lambda_i(t).\]
The first sum on the right vanishes by \eqref{eq:foc}. With $a_i=(u_i(0)^2+u_i(1)^2)^{1/2}$ the Cauchy-Schwarz inequality shows that the last sum is at least $\sum_i\omega_iq_ia_i^2-\sum_{i,j}\omega_i(P_{ij}+M_{ij})a_ia_j=a\T\diag(\omega)Ha\ge0$. So $\Phi(x)\le Y(\xo)$. As $\xo$ is admissible, $V=Y(\xo)=\Ys$, and Theorem \ref{thm:two}(c) applies.
\end{proof}

\begin{corollary}[one species]\label{cor:one}
Let $n=1$, $r>0$ and $q>P-M$; {\upshape(B)} is not assumed. Constant culling is best for every timing if and only if $q\ge P+M$.
\end{corollary}
\begin{proof}
Let $a=q-P+M>0$. The function $Y(x)=px(1-e^{ax-r})$ is positive for $0<x<r/a$ and negative beyond. So the admissible constants are those in $[0,r/a]$, and $Y$ has a maximizer $\xo$ in the interior of this interval, with $E<1$ and $Y(\xo)=\Ys$. The equation $Y'(\xo)=0$ is \eqref{eq:foc}.

Let $q\ge P+M$. Then $q>P$, since $q=P$ would imply $M=0$ and $q=P-M$. So (B) holds, and $\omega H=\omega(q-P-M)\ge0$. Proposition \ref{prop:suff} applies.

Let $q<P+M$, that is, $q-P<M$. Take the basic timing and births $2\xo$ in even years and 0 in odd years. The share needed is $e^{2(q-P)\xo-r}<e^{(q-P+M)\xo-r}=E<1$. So these births are admissible, and their average yield $p\xo(1-e^{2(q-P)\xo-r})$ is larger than $Y(\xo)=\Ys$.
\end{proof}

Competition within a year class favours constant births. Effects between year classes, gains and burdens alike, favour births that alternate, and the switch is at equality. The proof shows how the gain arises: the same number of animals is born in half of the years, all gains are kept, and no burden is felt. For example, let $q=1$, $P=0$, $M=4$, $r=4$, $p=1$. The solution of $(1+z)e^{z-4}=1$ is $z=2.6934$. The best constant births are $z/5$ with the share $1/(1+z)=0.271$ and $\Ys=0.3928$. The best pulse has the births $z$ and $0$ and the same share, and $V=0.9821=\frac52\Ys$.

\subsection{A predator and its prey}

Let $n=2$. Species 1, the predator, gains $P_{12}=P$ from species 2, the prey, and burdens it with $M_{21}=M$. There are no other effects. Condition (B) holds for all $P$ and $M$. For predator births $x,x'$ in two consecutive years let
\begin{equation}\label{eq:R}
 R(x,x')=\max_{y\ge0}\Bigl\{p_1x\bigl(1-e^{q_1x-r_1-Py}\bigr)+p_2y\bigl(1-e^{q_2y-r_2+Mx'}\bigr)\Bigr\}.
\end{equation}

\begin{corollary}[predator and prey]\label{cor:pred}
\begin{enumerate}
\item[(a)] We have $V=\max_{x,x'\ge0}\frac12\bigl[R(x,x')+R(x',x)\bigr]$. So constant culling is best for every timing if
\begin{equation}\label{eq:test}
 R(x,x')+R(x',x)\le2\Ys\qquad\text{for all }x,x'\ge0 .
\end{equation}
\item[(b)] If at some maximizing pulse the share of the prey is at most $1$ in every year with prey births, then constant culling is best for every timing if and only if \eqref{eq:test} holds.
\item[(c)] The maximizer $y$ in \eqref{eq:R} is unique. It is $0$ or the unique root of
\[(1+q_2y)\,e^{q_2y-r_2+Mx'}=1+\frac{Pp_1}{p_2}\,x\,e^{q_1x-r_1-Py}.\]
\end{enumerate}
\end{corollary}
\begin{proof}
In $2\Phi$ the prey births of year $t$ appear only together with the predator births of the same year, which they feed, and of the year $t+1$, by which they are burdened. So for fixed predator births the maximum over the prey births splits into the two terms $R$. This is (a), with Theorem \ref{thm:two}(a). No species gains from the predator, so its shares are below 1 by Theorem \ref{thm:two}(b), and (b) follows from Theorem \ref{thm:two}(c). For (c), the derivative of the bracket in \eqref{eq:R} with respect to $y$ is $p_2$ times the right side minus the left side. The left side increases strictly in $y$ and the right side does not increase.
\end{proof}

\begin{figure}[t]
\centering

\caption{Predator and prey with $P=1/3$, $q=(1.4,1.6)$, $p=(1,1)$, $r=(4.5,5.5)$. \textbf{a}: The best constant yield and the bound $V$, which is attained by an admissible pulse at all points shown. Constant culling is best for every timing up to $M=1.894$. \textbf{b}: Births of the best pulse in even and odd years. Below the threshold the two years are equal, and only one curve per species is drawn. Above it the births of predators in odd years are 0, so this curve lies on the axis. Values from numerical maximization.}
\label{fig:burden}
\end{figure}

Figure \ref{fig:burden} shows an example. By numerical maximization constant culling is best for every timing up to $M\approx1.894$. There the best cull jumps from constant births $(1.613,0.968)$ of predator and prey to a pulse that keeps predators only in every second year class, with abundant prey in the same years.  The constant births stay a strict local maximum of $\Phi$ up to $M=1.985$. So a comparison with small pulses of period two does not find the threshold. At $M=2$ the best pulse has the predator births $2.559$ and $0$ and the prey births $2.515$ and $0.125$ in the two years, with shares of at most $0.833$, and it yields $2.1\,\%$ more than the best constant cull. For $M\ge2.05$ both species are present only in every second year, so $V$ no longer depends on $M$. From $M=2.1$ on, for all values computed, the best constant cull has removed the predator.

Table \ref{tab:ex} lists further examples. The values come from numerical maximization. In each row the largest share of the best pulse is below 1, so $V$ is the largest average yield over all timings. For the three species the change comes at $M_{ij}=\frac12$, where the constant births $x$ and the births $2x$ in every second year have the same yield. For larger burdens all three species do best when they breed in the same years, so that no burden is felt.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{8.1cm}cc>{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Web (all prices 1) & $\Ys$ & $V$ & best pulse\\
\midrule
Three species, each burdened by both others with 0.45; $q_i=1$, $r_i=3$ & 2.002 & 2.002 & constant\\
The same with 0.55 & 1.811 & 1.902 & births in every second year\\
The same with 0.7 & 1.585 & 1.902 & births in every second year\\
One species, burden 4; $q=1$, $r=4$ & 0.393 & 0.982 & births in every second year\\
Predator and prey, gain 0.4, burden 1, prey also burdened by its own year classes with 0.8; $q=(1.4,1)$, $r=(3,4)$ & 1.626 & 1.718 & predator 1.932 and 0.391, prey 2.535 and 0\\
\bottomrule
\end{tabular}
\caption{Best constant yield and two-year bound in five webs.}
\label{tab:ex}
\end{table}

\section{A best pulse attracts}\label{sec:attract}

In this section a pulse $x\ne0$ is given, and its shares are repeated with no reaction to the state.

\paragraph{Classes.} A \emph{class} is a pair $c=(i,\tau)$ of a species and a parity $\tau\in\{0,1\}$, and $x_c=x_i(\tau)$. The year class $(i,t)$ belongs to the class $(i,t\bmod2)$. Let $U=\{c:x_c>0\}$ be the set of classes \emph{in use}, and $X=\diag(x_c)_{c\in U}$. On all classes let
\[G=\begin{pmatrix}P&M\\M&P\end{pmatrix},\qquad\mathbf H=\begin{pmatrix}Q-P&-M\\-M&Q-P\end{pmatrix}\]
in blocks by parity. A subscript $U$ denotes the restriction to $U$. We write $Q_U$ for the diagonal matrix with the entry $q_i$ at $(i,\tau)\in U$, so $H_U:=\mathbf H_U=Q_U-G_U$. Let
\[C=I+H_UX .\]
Both $H_U$ and $C$ are Z-matrices, and neither contains the timing. The row of $H_U$ for a class compares the limitation within the class, on the diagonal, with all effects that it receives from classes in use: gains from classes of the same parity and burdens from classes of the other parity. That $H_U$ is a nonsingular M-matrix means that, with suitable weights, limitation wins in every row. Then a deviation from the pulse shrinks as it is passed on.

\paragraph{Fixed shares.} With the shares $E_i(t)$ of $x$ from \eqref{eq:Phi}, the cull is $s_i(t)=E_i(t)\,b_i(t-T_i)$ if $x_i(t)>0$, and $s_i(t)=0$ if $x_i(t)=0$. The shares can be applied if $x$ is admissible. The proofs hold for any $E>0$. A \emph{good start} is a history with $b_i(t)>0$ for all $-T_i\le t<0$ for which $(i,t)$ belongs to a class in use. It is arbitrary otherwise. For a parity timing and a good start, births at $t\ge0$ are positive exactly in the classes in use. Let $d=b-x$ and, on classes in use, $\nu=\log(b/x)$, which has the same sign as $d$. The logarithm of \eqref{eq:model} for $b$ minus the one for $x$ is, exactly,
\begin{equation}\label{eq:dev}
 \nu_i(t)+q_id_i(t)=\nu_i(t-T_i)+\sum_jP_{ij}(k^+_{ij}*d_j)(t)-\sum_jM_{ij}(k^-_{ij}*d_j)(t)
\end{equation}
for $t\ge0$ and $(i,t)$ in use. The rates $r$ and the shares have dropped out.

\subsection{An identity for the yield}

Let $\varphi(a)=e^a-1-a\ge0$.

\begin{lemma}\label{lem:identity}
Let $x\ne0$ be a pulse that satisfies \eqref{eq:stat} on the classes in use. Let the timing be a parity timing, or let $x$ be constant and the timing arbitrary. Let $b$ be a bounded sequence whose births at $t\ge0$ are positive exactly in the classes in use, with parents $s$ from \eqref{eq:parents}, and put $\hat s_i(t)=x_i(t)E_i(t)$ and $\sigma_i(t)=\log(s_i(t)/\hat s_i(t))$. Then
\[\sum_{t<N}\sum_ip_i(b_i-s_i)(t)-\sum_{t<N}\sum_ip_i(x_i-\hat s_i)(t)=\sum_{t<N}\sum_iS_i(t)\bigl[\varphi(\nu_i(t))-\varphi(\sigma_i(t))\bigr]+O(1),\]
where $t\ge0$, the last sum is over classes in use, and $O(1)$ is bounded in $N$. If $b$ is periodic on $\Z$, there is equality of the averages, without $O(1)$.
\end{lemma}
\begin{proof}
By \eqref{eq:parents}, $\sigma_i=\nu_i+q_id_i+\sum_j[M_{ij}k^-_{ij}*d_j-P_{ij}k^+_{ij}*d_j]$. Multiply by $S_i(t)$, sum over $i$ and $t$ and shift the lags. As $d$ and the lags are bounded, this costs $O(1)$. For a parity timing $S_i(t+a)$ is $S_i(t)$ for the lags $a$ of gains and $S_i(t+1)$ for those of burdens. For constant $x$ it does not depend on $t$. The factor of $d_j(t)$ is therefore
\[q_jS_j(t)+\sum_iM_{ij}S_i(t+1)-\sum_iP_{ij}S_i(t)=p_j-\frac{S_j(t)}{x_j(t)}\]
by \eqref{eq:stat}. Since $d_j/x_j=e^{\nu_j}-1$, we get $\sum S_i\sigma_i=\sum[S_i\nu_i+p_id_i-S_i(e^{\nu_i}-1)]+O(1)$, that is, $\sum p_id_i=\sum S_i[\sigma_i+\varphi(\nu_i)]+O(1)$. The left side of the assertion is $\sum[p_id_i-S_i(e^{\sigma_i}-1)]$, because $p_i\hat s_i=S_i$. Insert the formula for $\sum p_id_i$.
\end{proof}

\subsection{What maximality gives}

\begin{theorem}\label{thm:max}
Assume {\upshape(B)}, let $x\ne0$ be a maximizer of $\Phi$, admissible or not, and $D=\diag(S_c)_{c\in U}$ with $S_{(i,\tau)}=p_ix_i(\tau)E_i(\tau)$.
\begin{enumerate}
\item[(a)] The matrix $C\T DC-D$ is positive semidefinite, and $C$ is a nonsingular M-matrix.
\item[(b)] The matrix $H_U$ is an M-matrix.
\item[(c)] If $H_U$ is singular, then $U$ is a disjoint union of a set $U_0$, which may be empty, and one or more nonempty sets $W_1,W_2,\dots$, with $G_{cc'}=0$ for $c,c'$ in different sets. The matrix $H_{U_0}$ is nonsingular, and each $H_{W_k}$ is irreducible and singular. Each $W_k$ contains classes of both parities, and there are vectors $u,g>0$ on $W_k$ with $H_{W_k}u=0$ and $g\T H_{W_k}=0$.
\item[(d)] In {\upshape(c)} let $v_c=(-1)^\tau u_c$ for $c=(i,\tau)\in W_k$ and $v_c=0$ otherwise. The set of $\theta\in\R$ with $x+\theta v\ge0$ is a bounded interval $[\theta_-,\theta_+]$ with $\theta_-<0<\theta_+$. For all $\theta$ in it, $x+\theta v$ is a maximizer of $\Phi$ with the same shares on $U$ as $x$. At both ends at least one class of $U$ is absent.
\item[(e)] If $V>0$, there is a maximizer of $\Phi$ for which the matrix in {\upshape(b)} is nonsingular. If $x$ is admissible, it can be chosen admissible.
\end{enumerate}
Parts {\upshape(a)} and {\upshape(b)} also hold without {\upshape(B)}, and for a pulse $x\ne0$ that need not maximize $\Phi$, if $E_c<1$ for all $c\in U$ and $J\le\Phi(x)$ for every parity timing, every admissible cull and every history.
\end{theorem}

\begin{proof}
(a) \emph{The inequality used.} Let $\eta\in[0,1]$. Consider the parity timing with $T_i=6$ in which gains have the lags 2, 4, 6 with the masses $\frac{1-\eta}3,\frac{1-\eta}3,\eta+\frac{1-\eta}3$, and burdens have the lags 1, 5, 3 with the same masses. We claim
\begin{equation}\label{eq:local}
 \cY(b)\le\cY(x)=\Phi(x)
\end{equation}
for all 6-periodic $b$ with the same classes in use as $x$ and $\max|\log(b/x)|$ small. If $x$ maximizes $\Phi$ and (B) holds, this is Proposition \ref{prop:core}, even for all periodic $b$. Under the other hypothesis, the parents needed for $b$ are $\hat s_i(t)e^{\sigma_i(t)}$ with small $\sigma$, so they are fewer than $b_i(t)=b_i(t-6)$. So $b$ is admissible and \eqref{eq:local} holds by assumption. In both cases \eqref{eq:local} for births of period two shows that $\partial\Phi/\partial x_c=0$ for $c\in U$, which is \eqref{eq:stat}. Lemma \ref{lem:identity} and \eqref{eq:local} give
\begin{equation}\label{eq:second}
 \text{average over $t$ of }\sum_iS_i(t)\bigl[\varphi(\nu_i(t))-\varphi(\sigma_i(t))\bigr]\le0 .
\end{equation}

\emph{Test births.} Let $\zeta\in\R^U$, let $\gamma(t)=1,-1,0$ for $t\equiv0,1,2$ modulo 3, and
\[\nu_i(t)=\varepsilon(-1)^t\gamma(t)\,\zeta_{(i,t\bmod2)} .\]
This has period 6, and $d=x\nu+O(\varepsilon^2)$. Modulo 3 the lags 2, 4, 6 are 2, 1, 0, and the lags 1, 5, 3 are 1, 2, 0. The sum of $\gamma$ over three consecutive years is 0, so averaging $\gamma$ with either of the two measures multiplies it by $\eta$. A burden comes from the other parity, where $(-1)^t$ has the other sign. So
\[\sigma_i(t)=\varepsilon(-1)^t\gamma(t)\,(C_\eta\zeta)_{(i,t\bmod2)}+O(\varepsilon^2),\qquad C_\eta=I+Q_UX-\eta G_UX .\]
In six years, $\gamma^2$ has the same sum over the even and over the odd years. Insert this in \eqref{eq:second}, divide by $\varepsilon^2$ and let $\varepsilon\to0$. With $|\zeta|_D^2=\zeta\T D\zeta$ the result is
\begin{equation}\label{eq:expand}
 |C_\eta\zeta|_D\ge|\zeta|_D\qquad\text{for all }\zeta\in\R^U,\ \eta\in[0,1].
\end{equation}
For $\eta=1$ this is the first claim, since $C_1=C$. As $D$ is positive definite, $C_\eta$ is nonsingular for all $\eta\in[0,1]$. Let $\rho$ be the spectral radius of $(I+Q_UX)^{-1}G_UX\ge0$. If $\rho\ge1$, then $C_{1/\rho}$ would be singular, by the Perron-Frobenius theorem. So $\rho<1$, and $C$ is a nonsingular M-matrix.

(b) We have $C^{-1}\ge0$, and by \eqref{eq:expand} the matrix $\widehat C=D^{1/2}C^{-1}D^{-1/2}\ge0$ has Euclidean operator norm at most 1. So the spectral radius of $C^{-1}$ is at most 1. The smallest real eigenvalue of the nonsingular M-matrix $C$ is the inverse of this spectral radius, so it is at least 1. Hence $C-I=H_UX$ is an M-matrix, and so is $H_U$.

(c) Let $H_U$ be singular. Then $C$ has the eigenvalue 1, the spectral radius of $\widehat C$ is 1, and there is $\pi\ge0$, $\pi\ne0$, with $\widehat C\pi=\pi$. Choose $\pi$ with minimal support $W$. Since $\|\widehat C\|\le1$, we have $|\widehat C\T\pi-\pi|^2=|\widehat C\T\pi|^2-2\pi\T \widehat C\pi+|\pi|^2\le0$, so $\widehat C\T\pi=\pi$. For $c\notin W$ the equations $(\widehat C\pi)_c=0$ and $(\widehat C\T\pi)_c=0$ give $\widehat C_{cc'}=\widehat C_{c'c}=0$ for all $c'\in W$. So $\widehat C$, and therefore $C^{-1}$, $C$ and $H_U$, are block diagonal with respect to $W$ and $U\setminus W$.

The block $\widehat C_W$ is irreducible. Otherwise there is a set $W'$ with $\emptyset\ne W'\subsetneq W$ and $\widehat C_{cc'}=0$ for $c\in W\setminus W'$, $c'\in W'$. The equation $\widehat C\T\pi=\pi$ on $W'$ then says that $\widehat C_{W'}$ has the positive left fixed vector $\pi|_{W'}$. So its spectral radius is 1, and it has a right fixed vector $f\ge0$, $f\ne0$. Extended by 0, $f$ is also fixed by $\widehat C$ and has a smaller support than $\pi$, a contradiction. Hence $C_W$ and $H_W$ are irreducible, and $H_W$ is a singular M-matrix, since $C_W$ has the eigenvalue 1. The vectors $u$ and $g$ exist by the Perron-Frobenius theorem. If $H_{U\setminus W}$ is singular, repeat the argument there. If all classes in $W$ had the same parity, $H_W$ would be a principal submatrix of $Q-P$, which is nonsingular by (B).

(d) In the rows of $W_k$, the equation $H_{W_k}u=0$ reads $((Q-P)v(\tau)+Mv(\tau+1))_i=0$ after multiplication by $(-1)^\tau$. The rows of $U$ outside $W_k$ do not contain $v$. So the exponents of $E_c$, $c\in U$, are the same for $x+\theta v$ as for $x$. Hence $\Phi(x+\theta v)=\frac12\sum_{c=(i,\tau)\in U}p_i(1-E_c)(x+\theta v)_c$ is affine in $\theta$ as long as $x+\theta v\ge0$. It is maximal at the interior point $\theta=0$, so it is constant. By (c) $v$ has entries of both signs, so the interval is bounded, and a class vanishes at each end.

(e) If $H_U$ is singular, go to an end of the interval in (d). This gives a maximizer with fewer classes in use and the same shares on them. After finitely many steps the matrix is nonsingular, or no class is left. The latter is impossible, since $V>0=\Phi(0)$.
\end{proof}

\begin{remark}\label{rem:local}
For $\eta=1$ the inequality \eqref{eq:expand} is the second-order condition for $\Phi$, and it holds at every local maximum. That $C$ is an M-matrix uses more, and it can fail at a local maximum that is not global. For one species with $q=0.5$, $P=0$, $M=2.5$, $r=5$ the best constant $\xo=1.1656$ is a strict local maximum of $\Phi$ with the value $0.906p$. There $\mathbf H$ has the eigenvalue $q-M=-2$, so it is not an M-matrix. The maximum is $V=2.719p$, with the births $6.993$ and $0$.
\end{remark}

\subsection{Stability does not depend on the parity timing}

The \emph{multipliers} of a pulse under fixed shares are the eigenvalues of the linearized two-year map on histories. The pulse is unstable if one of them lies outside the closed unit disc.

\begin{theorem}\label{thm:stab}
Let $x\ne0$ be any pulse, held by its shares, and let the timing be any parity timing. Neither {\upshape(B)} nor optimality is assumed.
\begin{enumerate}
\item[(a)] If $H_U$ is a nonsingular M-matrix, all multipliers lie strictly inside the unit circle, and the births converge to $x$ from every good start. For $c=(i,\tau)\in U$ let
\begin{align*}
 \cC_c=\sum_{-T_i\le t<0,\ t\equiv\tau}|\nu_i(t)|
 &+\sum_jP_{ij}\sum_ak^+_{ij}(a)\sum_{-a\le t<0,\ t\equiv\tau}|d_j(t)|\\
 &+\sum_jM_{ij}\sum_ak^-_{ij}(a)\sum_{-a\le t<0,\ t\equiv\tau+1}|d_j(t)|,
\end{align*}
with congruences modulo 2. Then
\begin{equation}\label{eq:sum}
 \sum_{t\ge0,\ t\equiv\tau}|b_i(t)-x_i(t)|\le\bigl(H_U^{-1}\cC\bigr)_{(i,\tau)} .
\end{equation}
\item[(b)] If $H_U$ is a singular M-matrix, all multipliers lie in the closed unit disc, and $1$ is one of them.
\item[(c)] If $H_U$ is not an M-matrix, there is a real multiplier above $1$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{The bound \eqref{eq:sum}.} Since $\nu$ and $d$ have the same sign, \eqref{eq:dev} gives
\begin{equation}\label{eq:abs}
 |\nu_i(t)|+q_i|d_i(t)|\le|\nu_i(t-T_i)|+\sum_jP_{ij}(k^+_{ij}*|d_j|)(t)+\sum_jM_{ij}(k^-_{ij}*|d_j|)(t).
\end{equation}
Let $\Sigma_c(N)=\sum|d_i(t)|$ over $0\le t\le N$, $t\equiv\tau$. Sum \eqref{eq:abs} over these $t$. The terms with $\nu$ telescope, because $T_i$ is even. Gains come from the same parity and burdens from the other one. Classes that are not in use have $d=0$ for $t\ge0$. So $Q_U\Sigma(N)\le\cC+G_U\Sigma(N)$, that is, $H_U\Sigma(N)\le\cC$. In (a) $H_U^{-1}\ge0$, which gives \eqref{eq:sum} and $d(t)\to0$.

\emph{Multipliers.} Classes that are not in use have births 0 for $t\ge0$ and contribute only the multiplier 0. A multiplier $\mu=z^2\ne0$ belongs to a solution $\nu_i(t)=Z_i(t)z^t$ of the linearization of \eqref{eq:dev}, in which $d$ is replaced by $x\nu$, with $Z\ne0$ of period two and supported in $U$. If $|z|\ge1$, taking absolute values gives, with $|Z|=(|Z_c|)_{c\in U}$,
\begin{equation}\label{eq:mult}
 (H_UX|Z|)_c\le-\bigl(1-|z|^{-T_i}\bigr)|Z_c|\le0 .
\end{equation}
In (a) this gives $X|Z|\le0$, so $Z=0$, a contradiction. In (b) let $|z|>1$ and $\delta=1-1/|z|$. Then $(H_U+\delta X^{-1})X|Z|\le0$ with a nonsingular M-matrix in brackets, and again $Z=0$. For the multiplier 1 take $u\ge0$, $u\ne0$, with $H_Uu=0$, and $\nu_i(t)=(-1)^tu_c/x_c$.

(c) For real $z\ge1$ let $G(z)$ be $G_U$ with $P_{ij}$ replaced by $P_{ij}\sum_ak^+_{ij}(a)z^{-a}$ and $M_{ij}$ by $M_{ij}\sum_ak^-_{ij}(a)z^{-a}$, and let $\rho(z)$ be the spectral radius of the nonnegative matrix $\diag(1+q_ix_c-z^{-T_i})^{-1}G(z)X$. It is continuous. The number $\rho(1)$ is the spectral radius of $Q_U^{-1}G_U$, which is above 1, and $\rho(z)\to0$ as $z\to\infty$. So $\rho(z)=1$ for some $z>1$. With a Perron vector $\pi$ the sequence $\nu_i(t)=(-1)^t\pi_cz^t$ solves the linearized equation, and $z^2>1$ is a multiplier.
\end{proof}

The matrix $H_U$ does not contain the timing. If it is nonsingular, a pulse is stable for all parity timings or unstable for all of them. The reason is an order. If deviations are counted positively in even years and negatively in odd years, all terms on the right of \eqref{eq:dev} have positive coefficients.

\subsection{The degenerate case}

In the degenerate case there is a whole segment of best pulses, and the start decides which of them is approached. If the breeding ages and lags have a common structure, the years can fall into parts that never influence each other, and each part may choose its own point of the segment. An example is one species with $P=0$ and $q=M$, breeding at age 6 and with its burden at lag 3. The years $t$ and $t+3$ are linked, but $t$, $t+1$ and $t+2$ are not, so there are three parts. The following graph describes these parts. Let $H_U$ be singular in Theorem \ref{thm:max}, and let $W=W_k$ be one of its sets, with $u,g,v,\theta_\pm$ as there. For a parity timing let $\Gamma_W$ be the graph whose nodes are the $(i,t)$, $t\in\Z$, that belong to a class in $W$. A node $(i,t)$ \emph{receives} from the nodes $(i,t-T_i)$, $(j,t-a)$ with $P_{ij}k^+_{ij}(a)>0$ and $(j,t-a)$ with $M_{ij}k^-_{ij}(a)>0$, as far as they are nodes, and it is joined to them by an edge.

\begin{theorem}\label{thm:deg}
Assume {\upshape(B)}, let $x\ne0$ be a maximizer of $\Phi$ with singular $H_U$, held by its shares, and let the timing be a parity timing. From every good start the births on the classes of $U_0$ converge to $x$. For every $W=W_k$ and every component $\Gamma$ of $\Gamma_W$ there is $\theta_\Gamma\in(\theta_-,\theta_+)$ with $b-(x+\theta_\Gamma v)\to0$ on $\Gamma$. The graph $\Gamma_W$ has at most $\frac12\min T_i$ components, where the minimum is over the species that occur in $W$.
\end{theorem}

So the limit is composed of maximizers of $\Phi$ with the same shares, one on each of finitely many parts that do not interact. If in every $W_k$ some species breeds at age 2, as in the basic timing, each $\Gamma_{W_k}$ is connected, and the births converge to one pulse $x+\sum_k\theta_kv^{(k)}$, where $v^{(k)}$ is the vector $v$ of $W_k$. This pulse is a maximizer of $\Phi$: the $v^{(k)}$ have disjoint supports and none of them changes a share on $U$, so $\Phi$ is affine in the numbers $\theta_k$ together and constant, as in the proof of Theorem \ref{thm:max}(d).

\begin{proof}
The set $U_0$ does not interact with the rest of $U$. So the proof of Theorem \ref{thm:stab}(a) applies to it. The sets $W_k$ do not interact either. Fix $W$ and let $t\ge m$ from here on, so that histories in classes that are not in use no longer act. We write $\widehat T$ for a common multiple of all $T_i$.

\emph{Components.} We say that a node $n_1$ \emph{reaches} $n_2$ if one can walk from $n_1$ to $n_2$ along edges, each time to a node that receives from the present one. Since $H_W$ is irreducible, every node reaches nodes of every class in $W$. So every component contains all classes of $W$. The nodes $(i,t)$ and $(i,t+T_i)$ are joined, so the nodes of one class $(i,\tau)$ lie in at most $T_i/2$ components. This proves the last claim.

Write $n_1\rightsquigarrow n_2$ if $n_1$ reaches $n_2+\kappa\widehat T$ for some $\kappa\ge0$, where adding a number to a node shifts its year. The graph is invariant under even shifts, so this relation is transitive. If $n_2$ receives from $n_1$, then $n_1\rightsquigarrow n_2$. There is also a walk from $n_2$ to some node $n_1+\ell$ of the class of $n_1$. Together with the edge it leads from $n_1$ via $n_2$ to $n_1+\ell$, with $\ell>0$ even. Going round $\widehat T$ times leads from $n_2$ to $n_1+\widehat T\ell$, so $n_2\rightsquigarrow n_1$. Hence $n_1\rightsquigarrow n_2$ for any two nodes of the same component. As a node also reaches all its shifts by positive multiples of $\widehat T$, any two nodes $n_1,n_2$ of a component reach a common node $n_2+\kappa\widehat T$.

\emph{A distance that does not grow.} Let $b,b'$ be two solutions under the shares of $x$ that are positive on $W$, and $\delta_i=|\log(b_i/b'_i)|$, $\Delta_i=|b_i-b'_i|$. Equation \eqref{eq:dev} holds for the difference of the two solutions, so \eqref{eq:abs} holds with $\delta,\Delta$ in place of $|\nu|,|d|$. Let $g_i(t)$ be the entry of $g$ for the class of $(i,t)$, and 0 if this class is not in $W$. Put
\[\Lambda(t)=\sum_i\sum_{t'=t-T_i+1}^tg_i(t')\delta_i(t')+\sum_{i,j,a}\sum_{t'=t-a+1}^tg_i(t'+a)\bigl[P_{ij}k^+_{ij}(a)+M_{ij}k^-_{ij}(a)\bigr]\Delta_j(t').\]
For $(j,t)$ in a class of $W$ the equation $g\T H_W=0$ says $\sum_ig_i(t)P_{ij}+\sum_ig_i(t+1)M_{ij}=q_jg_j(t)$. In the other classes in use the left side is 0 by Theorem \ref{thm:max}(c), and in classes that are not in use $\Delta_j(t)=0$. So $\Lambda(t)-\Lambda(t-1)$ equals the sum over $i$ of $g_i(t)$ times the left side minus the right side of \eqref{eq:abs}. This is at most 0, and it is 0 if and only if \eqref{eq:abs} is an equality for all nodes $(i,t)$ of this year.

\emph{Limit points.} With $b'=x$ the function $\Lambda$ bounds $\nu$ on $W$, since $g>0$. So $b$ stays in a compact set of positive births on $W$. Let $t_k\to\infty$ be multiples of $\widehat T$ such that $b(t+t_k)\to b^*(t)$ for every $t\in\Z$. Then $b^*$ is a solution on $\Z$, bounded and bounded away from 0 on $W$. For $\theta\in(\theta_-,\theta_+)$ the pulse $x+\theta v$ is a positive solution on $W$ under the same shares, by Theorem \ref{thm:max}(d). Since $\Lambda$ for the pair $b,x+\theta v$ converges as $t\to\infty$, it is constant for the pair $b^*,x+\theta v$. So for this pair \eqref{eq:abs} is an equality at every node. This means that in \eqref{eq:dev} all nonzero terms on the right have the sign of the left side. For $\tilde d_i(t)=(-1)^t(b^*-x-\theta v)_i(t)$ all terms on the right get positive coefficients. Hence, if $\tilde d>0$ at a node, then $\tilde d>0$ at every node that receives from it, and the same holds for $\tilde d<0$. As two nodes of a component $\Gamma$ reach a common node, $\tilde d$ cannot be positive at one and negative at the other.

\emph{The parameter.} So for each $\theta\in(\theta_-,\theta_+)$ the function $\tilde d=(-1)^t(b^*-x)-\theta u$ is $\ge0$ on all of $\Gamma$ or $\le0$ on all of $\Gamma$. It decreases strictly in $\theta$. Suppose it is $\ge0$ for all $\theta<\theta_+$. For $\theta=\theta_+$ some class $c\in W$ has $(x+\theta_+v)_c=0$, so $v_c<0$ and $c$ has odd parity. There $\tilde d\ge0$ means $b^*\le x+\theta v$, and letting $\theta\to\theta_+$ gives $b^*\le0$ at the nodes of $\Gamma$ in $c$, a contradiction. In the same way it is not $\le0$ for all $\theta>\theta_-$. So there is $\theta_\Gamma\in(\theta_-,\theta_+)$ with $\tilde d\ge0$ for $\theta<\theta_\Gamma$ and $\tilde d\le0$ for $\theta>\theta_\Gamma$. By continuity $\tilde d=0$ for $\theta=\theta_\Gamma$, that is, $b^*=x+\theta_\Gamma v$ on $\Gamma$.

\emph{Convergence.} Each component is invariant under the shift by $\widehat T$, so $b^*$ has the period $\widehat T$. The function $\Lambda$ for the pair $b,b^*$ does not increase, and it tends to 0 along $t_k$. So it tends to 0, and $b-b^*\to0$ on $W$.
\end{proof}

\subsection{Best pulses under fixed shares}

\begin{corollary}\label{cor:attract}
Assume {\upshape(B)}. Let $x\ne0$ be an admissible maximizer of $\Phi$, the timing a parity timing, and let the shares of $x$ be repeated, where year classes that $x$ does not use are culled completely.
\begin{enumerate}
\item[(a)] No multiplier has a modulus above $1$. All multipliers lie strictly inside the unit circle if and only if $\det H_U\ne0$, and also if and only if $x$ is not an interior point of a segment of maximizers of $\Phi$ with the same classes in use and the same shares on them. This does not depend on the parity timing.
\item[(b)] If $\det H_U\ne0$, the births converge to $x$ from every good start, with the bound \eqref{eq:sum}.
\item[(c)] If $\det H_U=0$, the births converge from every good start to a solution composed of maximizers, as in Theorem \ref{thm:deg}.
\item[(d)] If $V>0$, there is an admissible maximizer that attracts all its good starts as in {\upshape(b)}.
\end{enumerate}
\end{corollary}
\begin{proof}
All statements follow from Theorems \ref{thm:max}, \ref{thm:stab} and \ref{thm:deg}, except for one direction in (a). Suppose that $x+\theta v$ has the same shares on $U$ as $x$ for all small $|\theta|$, with $v\ne0$ supported in $U$. Comparing exponents gives $(Q-P)v(\tau)+Mv(\tau+1)=0$ in the rows of $U$. For $u_{(i,\tau)}=(-1)^\tau v_{(i,\tau)}$ this is $H_Uu=0$, so $\det H_U=0$.
\end{proof}

\begin{corollary}[errors]\label{cor:errors}
In Theorem {\upshape\ref{thm:stab}(a)} let the right side of \eqref{eq:model} be multiplied by $e^{\xi_i(t)}$, for random births, errors in the shares, or both. Then for every good start, all $N$ and all $c=(i,\tau)\in U$
\[\sum_{0\le t\le N,\ t\equiv\tau}|b_i(t)-x_i(t)|\le\bigl(H_U^{-1}(\cC+\Xi(N))\bigr)_c,\qquad\Xi_{(j,\tau)}(N)=\sum_{0\le t\le N,\ t\equiv\tau}|\xi_j(t)| .\]
So the average distance to $x$ is in the long run at most $H_U^{-1}$ times the average size of the errors, class by class.
\end{corollary}
\begin{proof}
Equation \eqref{eq:dev} has the additional term $\xi_i(t)$ and \eqref{eq:abs} the additional term $|\xi_i(t)|$. Sum as before.
\end{proof}

\paragraph{Example.} For the pair of Figure \ref{fig:burden} at $M=2$ the best pulse uses the predators of even years and the prey of all years. In the order predator even, prey even, prey odd,
\[H_U=
.\]
So the pulse attracts every good start for every parity timing. For the basic timing and the start at the best constant births, the sums of the distances over all years $t\ge0$ are $1.335$, $2.510$ and $2.945$ for the three classes, and here the bound \eqref{eq:sum} gives the same three numbers (Figure \ref{fig:attract}b).

\begin{figure}[t]
\centering
%
\caption{Repeated shares, basic timing. \textbf{a}: One species with $q=1$, burden 4, $r=4$. The constant share $0.271$ of the best constant cull is applied in every year. The equilibrium (dotted line) is unstable. From $1.001$ times the equilibrium in even years, and from a start far away, the births approach the best pulse $(2.693,0)$, which has the same share. \textbf{b}: The pair of Figure \ref{fig:burden} at $M=2$ with the shares of its best pulse. Shown is the sum of $|b_i(t)-x_i(t)|$ over both species and the years $t$ and $t+1$, for three good starts: the best constant births; a hundredth of the pulse, with births 0.01 in the class that the pulse does not use; and 0.02 predators in even years, none in odd years and 6 prey in every year.}
\label{fig:attract}
\end{figure}

\section{Constant culls}\label{sec:const}

A constant $x$ is an equilibrium for every timing, so its stability can be studied for all of them, not only for parity timings. We hold $x$ by its shares $E_i$ and cull species with $x_i=0$ completely. Let $H_0$ be the restriction of $H=Q-P-M$ to the species with $x_i>0$. A start is good if all year classes $-T_i\le t<0$ of these species are present.

\begin{theorem}\label{thm:const}
Let $x\ge0$, $x\ne0$, be constant. Condition {\upshape(B)} is assumed only where it is named.
\begin{enumerate}
\item[(a)] The following are equivalent: for every timing all multipliers lie in the closed unit disc; this holds for one parity timing; $H_0$ is an M-matrix. If $H_0$ is a nonsingular M-matrix, then for every timing the births converge to $x$ from every good start.
\item[(b)] Let $x$ be admissible and best for every timing, that is, $J\le Y(x)$ for all timings, admissible culls and histories. Suppose that one of the following holds: (i) $E_i<1$ for all $i$ with $x_i>0$; (ii) {\upshape(B)} holds and $\Phi\le Y(x)$. Then $H_0$ is an M-matrix. So a best constant cull of this kind is not unstable for any timing.
\item[(c)] The converse of {\upshape(b)} fails. Let $q=(1,1)$, $P_{12}=1.2$, $M_{21}=0.6$, all other effects $0$, $p=(1,3)$ and $r=(4,2)$. Every constant cull attracts all its good starts for every timing, and there is an admissible pulse with a larger average yield than $\Ys$.
\item[(d)] Let $H$ be nonsingular. Then $H$ is an M-matrix if and only if there are prices $p>0$ and growth rates $r$ for which a constant cull with all species present and $0<E_i<1$ for all $i$ is best for every timing.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $H_0$ be an M-matrix, and take any timing. A multiplier outside the closed unit disc would give a solution $\nu_i(t)=Z_iz^t$ with $|z|>1$ and $Z\ne0$ of the linearization of \eqref{eq:dev}. As $|z|^{-a}\le1$ for all lags, taking absolute values gives $(H_0X|Z|)_i\le-(1-|z|^{-T_i})|Z_i|$ with $X=\diag(x_i)$, and $Z=0$ follows as in Theorem \ref{thm:stab}(b). If $H_0$ is a nonsingular M-matrix, sum \eqref{eq:abs} over all $0\le t\le N$, without a distinction of parities. The vector $\Sigma(N)$ with the entries $\sum_{t\le N}|d_i(t)|$ satisfies $H_0\Sigma(N)\le\cC'$ with a vector $\cC'$ that depends on the start only. So $\Sigma(N)$ is bounded and $d\to0$.

It remains to show that $x$ is unstable for every parity timing if $H_0$ is not an M-matrix. Regard $x$ as a pulse. Then $U$ consists of both classes of every species with $x_i>0$. The matrix $Q_U^{-1}G_U$ commutes with the exchange of the two parities. If $\pi\ge0$ is a Perron vector, the sum of $\pi$ and its exchanged copy is one too, and it is the same in both parities. So the spectral radius is that of $Q^{-1}(P+M)$ restricted to the species with $x_i>0$. Hence $H_U$ is an M-matrix if and only if $H_0$ is, and Theorem \ref{thm:stab}(c) applies.

(b) In case (i) the last statement of Theorem \ref{thm:max} applies, with $Y(x)=\Phi(x)$. In case (ii) $x$ is a maximizer of $\Phi$. In both cases $H_U$ is an M-matrix, hence so is $H_0$, as just shown.

(c) The matrix $H$ has the rows $(1,-1.2)$ and $(-0.6,1)$. Its determinant is $0.28$, so it and its principal submatrices are nonsingular M-matrices, and (a) gives the first claim. The pulse with the births $(4.061,1.402)$ in even years and $(0,0)$ in odd years has the shares $0.198$ and $0.550$ and the average yield $2.5757$. For the constants use $e^z\ge\alpha(1+z-\log\alpha)$, with $\alpha=0.18$ in the share of species 1 and $\alpha=0.75$ in the share of species 2. For all $x\ge0$ this gives
\[Y(x)\le1.2314\,x_1+4.6028\,x_2-0.18\,x_1^2-2.25\,x_2^2-1.134\,x_1x_2 .\]
The quadratic form is negative definite, since $4\cdot0.18\cdot2.25>1.134^2$, and the maximum of the right side over $\R^2$ is below $2.39$. So $\Ys<2.4$.

(d) Suppose that such a cull exists. By (b), in the case $E_i<1$, $H=H_0$ is an M-matrix. Conversely, let $H$ be a nonsingular M-matrix. Then $Q-P=H+M$ is a nonsingular M-matrix, so (B) holds. By a classical fact there is $\omega>0$ such that $\diag(\omega)H+H\T\diag(\omega)$ is positive definite. Let $y>0$ with $(Q-P)\T y>0$, and put
\[x_i=\frac{y_i}{\omega_i},\qquad p=\omega+(Q-P+M)\T y,\qquad E_i=\frac{\omega_i}{p_i},\qquad r_i=((Q-P+M)x)_i-\log E_i .\]
Then $p>\omega$, so $0<E_i<1$, the $E_i$ are the shares of $x$, and \eqref{eq:foc} holds. Proposition \ref{prop:suff} shows that constant culling with $x$ is best for every timing.
\end{proof}

In (c) numerical maximization gives $\Ys=2.2815$, at the constant births $(2.427,0.360)$, and $V=2.5758$, which is $13\,\%$ more. Stability for every timing is a property of the web. Optimality for every timing also needs prices and growth rates that match.

\section{Unstable targets: averages and a feedback rule}\label{sec:rule}

If the best constant cull is not best for every timing, it can be unstable, as in Figure \ref{fig:attract}a. If it takes some animals of every species present, repeating its shares then loses nothing on average.

\begin{theorem}\label{thm:average}
Assume {\upshape(B)}. Let $x\ne0$ be a best constant cull with $E_i<1$ for all $i$ with $x_i>0$. Repeat its shares and cull the species with $x_i=0$ completely. Then for every timing and every good start
\[\liminf_{N\to\infty}\frac1N\sum_{t<N}\sum_ip_i\bigl(b_i(t-T_i)-s_i(t)\bigr)\ge\Ys .\]
\end{theorem}
\begin{proof}
The shares stay below 1 under small changes of the $x_i>0$, so $x$ is a local maximum of $Y$ in these variables. Hence \eqref{eq:stat} holds. The solution $b$ is bounded by Lemma \ref{lem:bounded}, so Lemma \ref{lem:identity} applies. Here $s_i(t)=E_ib_i(t-T_i)$ and $\hat s_i=E_ix_i$, so $\sigma_i(t)=\nu_i(t-T_i)$. Since $S_i$ is constant, the sum on the right of the identity telescopes, and
\[\sum_{t<N}\sum_iS_i\bigl[\varphi(\nu_i(t))-\varphi(\nu_i(t-T_i))\bigr]\ge-\sum_iS_i\sum_{t=-T_i}^{-1}\varphi(\nu_i(t)),\]
which does not depend on $N$. The shift from $b_i(t)$ to $b_i(t-T_i)$ in the yield costs $O(1)$.
\end{proof}

In the example of Figure \ref{fig:attract}a the average is $\frac52\Ys$. The theorem does not say that the births stay away from 0, and in the example one of the two year classes dies out.

A manager who wants to stay at a target, stable or not, can react to the state. Let $\hat b$ be periodic births that solve \eqref{eq:model} on $\Z$ for some timing with parents $\hat s_i(t)\le\hat b_i(t-T_i)$. The \emph{rule} with target $\hat b$ is: compute from the births of the last years the number of parents that produces the target births this year, and leave this number; if there are fewer animals, cull none. In formulas,
\begin{equation}\label{eq:rule}
 s_i(t)=\min\bigl(b_i(t-T_i),\ \hat b_i(t)\,e^{q_i\hat b_i(t)-r_i+L_i(t)}\bigr).
\end{equation}
For a target $\hat b$ we call a start good if $b_i(t)>0$ for all $-T_i\le t<0$ with $\hat b_i(t+T_i)>0$.

\begin{theorem}\label{thm:rule}
Assume {\upshape(B)}, and let $\hat b$ be a target as above. The timing is arbitrary, but it is the same for the target and for the births.
\begin{enumerate}
\item[(a)] Under the rule \eqref{eq:rule} the births converge to the target from every good start, $b_i(t)\le\hat b_i(t)$ for all $t\ge0$, and $\sum_{t\ge0}(\hat b-b)(t)\le(Q-P)^{-1}\cC$ with
\[\cC_i=\sum_{t=-T_i}^{-1}\Bigl(\log\frac{\hat b_i(t)}{b_i(t)}\Bigr)_++\sum_jP_{ij}\sum_{t=-m}^{-1}(\hat b_j-b_j)_+(t)+\sum_jM_{ij}\sum_{t=-m}^{-1}(b_j-\hat b_j)_+(t),\]
where the first sum is over years with $\hat b_i(t+T_i)>0$.
\item[(b)] From a start that is not good no admissible cull leads to births with $b-\hat b\to0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $t\ge0$. If the minimum in \eqref{eq:rule} is the second entry, $b_i(t)=\hat b_i(t)$. If it is only the first entry, then $b_i(t)<\hat b_i(t)$, and we say that $i$ \emph{misses} its target. This shows $b\le\hat b$ for $t\ge0$. If $\hat b_i(t)>0$, then $\hat b_i(t-T_i)>0$, and good starts give $b_i(t)>0$ by induction. Let $\psi_i(t)=(\log(\hat b_i(t)/b_i(t)))_+$ if $t\ge0$ and $\hat b_i(t)>0$, or if $t<0$ and $\hat b_i(t+T_i)>0$, and $\psi_i(t)=0$ otherwise. In a year in which $i$ misses its target, the logarithms of \eqref{eq:model} for $\hat b$ and $b$ give
\begin{align*}
 \psi_i(t)+q_i(\hat b_i-b_i)(t)&=\log\frac{\hat b_i(t-T_i)}{b_i(t-T_i)}+\log\frac{\hat s_i(t)}{\hat b_i(t-T_i)}\\
 &\quad+\sum_j\bigl[P_{ij}k^+_{ij}*(\hat b_j-b_j)+M_{ij}k^-_{ij}*(b_j-\hat b_j)\bigr](t).
\end{align*}
The second term on the right is at most 0. So for all $t\ge0$
\[\psi_i(t)-\psi_i(t-T_i)+q_i(\hat b_i-b_i)(t)\le\sum_j\bigl[P_{ij}k^+_{ij}*(\hat b_j-b_j)_++M_{ij}k^-_{ij}*(b_j-\hat b_j)_+\bigr](t).\]
In years without a miss this holds because the left side is $-\psi_i(t-T_i)\le0$. Sum over $0\le t\le N$. The terms with $\psi$ telescope, and $(b_j-\hat b_j)_+=0$ for $t\ge0$. With $\Sigma_i(N)=\sum_{t=0}^N(\hat b_i-b_i)(t)$ this gives $q_i\Sigma_i(N)\le\cC_i+\sum_jP_{ij}\Sigma_j(N)$. So $\Sigma(N)\le(Q-P)^{-1}\cC$, and $\hat b-b\to0$.

(b) If $b_i(t)=0$ for some $-T_i\le t<0$ with $\hat b_i(t+T_i)>0$, then $b_i(t+\kappa T_i)=0$ for all $\kappa\ge0$ and every cull, whereas $\hat b_i(t+\kappa T_i)$ takes the value $\hat b_i(t+T_i)>0$ for infinitely many $\kappa$, by periodicity.
\end{proof}

So an admissible best pulse, for a parity timing, and the best constant births, for every timing, can be held from every good start, also if the equilibrium is unstable under constant shares. The rule needs the parameters and the births of the last years. By contrast, Corollary \ref{cor:attract} shows that at a best pulse with a parity timing the shares alone suffice.

\section{Scope}\label{sec:scope}

\emph{Gains.} Condition (B) is assumed in Theorems \ref{thm:two}, \ref{thm:max}, \ref{thm:deg}, \ref{thm:average} and \ref{thm:rule} and in the statements derived from them, and Section \ref{sec:model} shows that $V$ can be infinite without it. If every maximizer of $\Phi$ needs more parents of a food species than were born, $V$ is an upper bound for the yield, and the paper does not say whether it is attained.

\emph{Model.} The contest within a year class has the form $ye^{qy}$, all other effects are linear in the exponent, each species breeds at one age and is culled just before breeding, and no animal is culled that would still have acted. There are no costs and no discounting. The environment is constant, apart from the errors in Corollary \ref{cor:errors}. Satiation of predators, space and Allee effects are not covered.

\emph{Timing.} Theorem \ref{thm:two} is for every timing. If some maximizer of $\Phi$ is admissible, the value $V$ is attained for some timing, but not for each one. So for a given timing the test is sufficient only. Theorems \ref{thm:max} to \ref{thm:deg} are about parity timings. For gains at odd lags or burdens at even lags, a pulse that is not constant is in general not a solution under these shares.

\emph{Starts.} Nothing is said about starts in which a year class in use is missing, except in Theorem \ref{thm:rule}(b). Convergence can be slow, and births can pass through very small values at which a real population would be lost.

\emph{Constant culls.} Theorem \ref{thm:const}(b) leaves open the case in which a species present is not culled at all at a constant cull that is best for every timing although $V>\Ys$.

\emph{Numbers.} The yields, births and thresholds in the examples are results of numerical maximization.

\emph{Proofs.} The proofs in this paper are written proofs. None of its statements is formalized in Lean.

Food species whose best pulse needs more parents than were born, species with several breeding ages, and errors in the feedback rule are treated in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/harmless-life-histories}.

\section*{Data and code}

The scripts are in the repository \url{https://github.com/ssenge/LAIF}, in the folder\\ \texttt{laif/harmless-life-histories/sim}. They are \texttt{all\_webs.py} (births of period up to 8 with free lags against $V$ in the examples of Table \ref{tab:ex} and in random webs), \texttt{two\_year\_examples.py} (thresholds of the predator-prey example), \texttt{attracting\_culls.py} (multipliers and convergence at best pulses) and \texttt{holding.py} (the feedback rule and averages under fixed shares). The script \texttt{culling\_figures.py}, which belongs to the source files of this paper, computes the data of the figures and the numbers in the tables and examples.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}